\documentclass[11pt,a4paper]{amsart}
\usepackage[margin=25mm,top=23mm,bottom=24mm,headheight=15pt,headsep=8mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,xcolor,fancyhdr,hyperref}
\definecolor{ink}{HTML}{162E48}
\definecolor{teal}{HTML}{08675F}
\hypersetup{colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
pdftitle={Rational points on random plane curves over rational function fields}}

\DeclareMathOperator{\Sym}{Sym}
\newtheorem{thm}{Theorem}
\newtheorem{prop}{Proposition}
\newtheorem{lemma}{Lemma}
\newcommand{\F}{\mathbf F_q}\newcommand{\PP}{\mathbf P}

\newcommand{\OO}{\mathcal O}\newcommand{\E}{\mathcal E}\newcommand{\C}{\mathcal C}
\newcommand{\rk}{\operatorname{rank}}\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Fr}{\operatorname{Fr}}
\newcommand{\dd}{\mathop{\rm d}\nolimits}

\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\title{\bfseries Rational points on random plane curves\\ over rational function fields}
\author{Jos\'e Felipe Voloch}
\address{School of Mathematics and Statistics, University of Canterbury, Christchurch 8140, New Zealand}
\email{felipe.voloch@canterbury.ac.nz}
\urladdr{https://www.math.canterbury.ac.nz/~f.voloch/}
\begin{document}
\maketitle
\begin{abstract}
Fix a finite field \(\F\). We show that for every fixed \(d\ge107\), almost all
plane curves of degree \(d\) over \(\F(t)\) have no rational point when
their equations are ordered by coefficient degree. The threshold decreases
to \(85\) in characteristic two and \(91\) in characteristic three.
A degeneration to a line arrangement gives global generation of a twisted
symmetric cube of the Kodaira--Spencer extension. We use this to bound
point heights by \(O(dB)\) for typical equations of coefficient degree at most
\(B\). Counting intersections with a coordinate line to second order
excludes points up to a height of order \(d^2 B\).
\end{abstract}

\section*{AI use}
\label{ai}

This paper is AI generated. 
The mathematical problem and the general strategy of adapting the geometry of numbers argument from \cite{PV} and combining it with upper bounds for the height of points were proposed by the author. The investigation was conducted through an extended interaction with OpenAI's ChatGPT, which generated most of the mathematical arguments, computations and exposition presented here.
Separate instances of ChatGPT were used to examine the arguments independently. 
The author would like to thank OpenAI for providing access to its models through the ChatGPT for Academic Researchers Program.

\section{Introduction}
Poonen and Voloch \cite{PV} conjectured that the proportion of degree-\(d\)
hypersurfaces in \(\PP^r\) over \(\mathbf Q\) having a rational point tends to
zero for \(d>r+1\), when ordered by height. We consider the analogous question
for plane curves over \(K=\F(t)\), where \(q\) is a power of a prime \(p\).
Here \(q\) and \(d\) are fixed throughout the limit.

Put \(A=\F[t]\), \(n=B+1\), \(A_{<n}=\{u\in A:\deg u<n\}\), and
\(N=\binom{d+2}{2}\). Let \(\mathcal F_{d,B}\) be the set of ternary forms
of degree \(d\) with coefficients in \(A_{<n}\). We give the set the uniform
measure, so the coefficients are independent. Write \(C_F\) for the
zero locus of \(F\) in \(\PP^2_K\).

\begin{thm}\label{thm}
For \(d\ge107\) one has
\[
\lim_{B\to\infty}q^{-N(B+1)}
\#\{F\in\mathcal F_{d,B}:C_F\text{ is smooth and }C_F(K)=\varnothing\}=1 .
\]
More precisely, the following starting degrees suffice.
\begin{center}
\begin{tabular}{@{}lccccc@{}}
\toprule
\(p\)&2&3&5 or 7&\(11\le p\le61\)&\(p\ge67\)\\
\midrule
Minimum \(d\) covered&85&91&103&105&107\\
\bottomrule
\end{tabular}
\end{center}
\end{thm}

The theorem counts equations, with no local solubility conditions.
The indicated degrees are sufficient bounds. The method leaves open the
question for quartics and septics.

\lead{Two height estimates.}
For \(P\in\PP^2(K)\), let \(h(P)\) be the maximum degree of its primitive
polynomial coordinates. Put \(s=3\lfloor(d-3)/2\rfloor-(d-2)\).
The two estimates used to prove Theorem~\ref{thm} are as follows.

\begin{prop}[Height]\label{height}
For fixed \(d\ge9\), with probability tending to one \(C_F\) is smooth and
every \(P\in C_F(K)\) satisfies
\[
 h(P)\le U(d)B,\qquad U(d)=16d+3s+3+\frac{8d^2+18d+2}{s}.
\]
\end{prop}
\begin{prop}[Counting]\label{count}
For fixed \(d\ge85\) and any fixed \(c<L_p(d)\), where
\[
 L_p(d)=\frac{2p-1}{6p-4}d(d-1),
\]
the probability of a point of height at most \(cB\) tends to zero.
\end{prop}
The distinction between the growth rates is decisive. We have
\(U(d)=33.5d+O(1)\), whereas \(L_p(d)\ge d(d-1)/3\).
Even the elementary count in \S 2, with cutoff \(d(d+1)/6\),
suffices in all sufficiently large degrees.

The height argument is related to Kim's use of the Kodaira--Spencer
extension \cite{Kim}. Here the curve varies, so one needs explicit
control of the dependence on its equation. In \S 3 we construct a
degeneration on which the splitting type can be read off one component
at a time. Section 4 turns global generation into an effective height
bound by using polynomial representatives of sections. Sections 5 and 6
refine the count using a sieve for the binary restriction and a lattice of
possible lifts. We compare the bounds in \S 7. The final sections treat
maximal variation and the septic case. An appendix gives a second geometric
argument in characteristic three.

\section{Counting points by restriction to a line}
For the counting argument in this section assume \(d\ge85\). Define the event \(E(c)\) that
some \(P\in C_F(K)\) has \(h(P)\le cB\). We first show
\[
             \Pr(E(c))=o(1)\qquad\bigl(c<d(d+1)/6\bigr). \tag{1}
\]

\lead{Small heights.}
There are \(O(q^{3h})\) points of height \(h\). At a fixed point the
coefficient evaluation \(F\mapsto F(P)\) has \(\F\)-rank at least
\(\min(n+dh,(d+1)n)\). To see this, homogenize the triple on the base
and extend constants. Choose two linear forms whose common zero misses
the image of the map from \(\PP^1\). Their evaluations \(u,v\) are
coprime forms of degree \(h\). The \(d+1\) products \(u^{d-i}v^i\)
have a free basis of \(d\) adjacent syzygies of degree \(h\), by reducing
successively modulo \(u\) and cancelling. This gives rank
\((d+1)n-d\max(0,n-h)\). Rank is unchanged by extending constants.
The constant-point case has rank \(n\).
Summing the resulting probabilities \(q^{-\rk}\) excludes all heights
\(h\le dn/3\). Indeed \(3h-\rk\le-n\) throughout this range.
This small-height estimate holds for every \(d\ge 4\).

\lead{Conditioning.}
For larger \(h\), choose a coordinate of maximum degree and scale it
to a monic polynomial \(x\). Write \(P=(x:y:z)\), \(Q=(y,z)^t\) and
\[
   F(X,Y,Z)=\sum_{i=0}^d X^i f_i(Y,Z),\qquad
   f=f_0,\quad \deg_{Y,Z} f_i=d-i .
\]
The case of each of the three coordinate choices is treated separately.
With probability \(1-o(1)\), \(g(T)=f(T,1)\) has degree \(d\) and is
irreducible over \(K\). Indeed at each of arbitrarily many fixed primes
the probability of an irreducible reduction of full degree is bounded
below by a positive constant depending on \(d\). Use the usual finite-field
count of monic irreducibles and take primes of sufficiently large degree.
The reductions become independent by the Chinese remainder theorem.
One such reduction suffices by Gauss's lemma. Fix such an \(f\).

\lead{Binary evaluation.}
A possible point supplies \(R=(y:z)\in\PP^1(A/(x))\) with \(f(R)=0\).
Use unimodular representatives modulo units. Write \(w_j\) for the
\(\F\)-rank of evaluation at \(R\) modulo \(x\) of degree-\(j\) binary
forms with coefficients in \(A_{<n}\). These ranks are nondecreasing in \(j\).
Indeed, after extending constants a linear form avoiding the finitely many
geometric residue points evaluates to a unit, even for nonreduced \(x\).

If \(D\ne0\) has binary degree \(j<d\), coefficient degree \(b\), and
\(D(R)=0\bmod x\), then
\[
       x\mid \Res(f,D)\ne0,\qquad h\le jB+db. \tag{2}
\]
For each prime power exactly dividing \(x\), move \(R\) to \((1:0)\) by
a change invertible over the local ring. Both leading coefficients vanish
modulo that prime power, so the Sylvester determinant vanishes there.
The change only scales the resultant by a unit. This proves divisibility,
and irreducibility gives nonvanishing. The degree bound follows from
bihomogeneity.

For fixed \(x,Q\) with the required reduction, the conditional probability
over the remaining coefficients is at most
\[
                        q^{-\sum_{j=0}^{d-1} w_j}. \tag{3}
\]
Indeed, after \(f_0,\ldots,f_{i-1}\) have been chosen, divide the partial
sum by \(x^i\) and reduce modulo \(x\). Unless divisibility has already
failed, this gives a prescribed value for \(f_i(Q)\bmod x\), of rank
\(w_{d-i}\). The unit relating \(Q\) to \(R\) preserves the rank.

\lead{Intermediate heights \(dn/3<h\le 2dn\).}
Take \(j=\lfloor d/6\rfloor\). By (2), evaluation in this degree
is injective on coefficients of degree \(<\ell\), where
\[
 \ell=\min\{n,\lceil(h-jB)/d\rceil\}\ge h/(2d).
\]
Thus \(w_j\ge(j+1)\ell>h/12\), and the \(d-j\) ranks from \(j\)
through \(d-1\) give a sum greater than \(5h\) for \(d\ge85\).
Equation (3) and the count of triples settle this interval.

\lead{Large heights \(h>2dn\).}
Now (2) precludes every relation with \(j<d\) and \(b\le B\).
Thus \(w_j=(j+1)n\) for every \(j<d\), and (3) yields the bound
\[
                 O\bigl(q^{3h-d(d+1)n/2}\bigr)
\]
for the expected number at height \(h\), conditional on the fixed \(f\).
This proves (1) after summing over heights and coordinate choices and
discarding the exceptional probability for \(f\).

\section{The deformation bundle on a union of lines}
For a smooth plane curve \(C=\{F=0\}\) and another degree-\(d\) form \(G\),
define the rank-two vector bundle
\[
 E=E(F,G)=\operatorname{coker}\left(
 \OO_C(-d)\xrightarrow{(G,\dd_{\PP^2} F)}
 \OO_C\oplus\Omega^1_{\PP^2}|_C\right).
\]
It is an extension of \(\omega_C=\OO_C(d-3)\) by \(\OO_C\).
Its class up to sign is the Kodaira--Spencer class of the deformation by
\(G\), by pushout of the conormal sequence. Write \(E_m\) for the pullback
under the power of absolute Frobenius raising functions to \(m\)-th powers.

\begin{lemma}\label{geom}
Let \(d\ge4\), \(a=\lfloor(d-3)/2\rfloor\) and \(s_j=ja-(d-2)\).
On a nonempty open set of pairs \((F,G)\) the curve \(C_F\) is smooth
and \((\Sym^3 E)(-s_3)\) is globally generated with vanishing first
cohomology. The same holds for \(E_m(-s_m)\) for any fixed power \(m\)
of \(p\).
\end{lemma}
\begin{proof}
Work over \(k=\overline{\F}\). Choose \(d\) distinct lines \(L_i=(l_i=0)\)
in \(\PP^2_k\) with no three concurrent, and let \(D_i\) be the divisor
of the \(d-1\) nodes on \(L_i\). Over \(S=\operatorname{Spec}k[[\tau]]\)
form the family \(\C\) and the deformation direction \(G_0\) given by
\[
  F_\tau=\prod_{i=1}^d l_i+\tau H,\qquad
  G_0=\sum_{i=1}^d M_i\prod_{j\ne i}l_j . \tag{4}
\]
Here \(H\) has degree \(d\) and is nonzero at the nodes, and the \(M_i\)
are linear forms to be chosen. We take \(H\) general so that the generic
fibre is smooth. Indeed smooth degree-\(d\) forms are a nonempty open
set by the incidence with singular points, using first jets in the plane.
We can make \(F_1\) smooth. The family is projective and flat, and its
total space is regular at every node because the \(\tau\)-derivative is a unit.

On \(\C\) use the cokernel defining \(E\), with plane differentials
relative to \(S\). Let \(\E\) be its double dual. We claim that there
is an exact sequence of vector bundles
\[
          0\longrightarrow\OO_{\C}\longrightarrow \E
            \longrightarrow\omega_{\C/S}\longrightarrow0 . \tag{5}
\]
This holds on the relative smooth locus. To check the claim at a node,
trivialize in an affine plane chart and divide the two entries of the
conormal map by the product of the other line equations. This is allowed
since on \(\C\) multiplying the equation by a unit multiplies its relative
differential by the same unit. The local equation and direction are
\[
       uv+\tau h=0,\qquad g=v m_i+u m_j+uv\,b ,
\]
where \(u=l_i,\ v=l_j\) in the chart, \(m_i,m_j\) are the affine linear forms
from (4), and \(h\) is a unit. On the total space the plane partials are
\(v(1-uh_u/h)\) and \(u(1-vh_v/h)\). Thus they generate \((u,v)\)
and \(g\) belongs to this ideal.

Choose a local ambient plane vector field along the family, \(V\), with
\(\dd F_\tau(V)=G_0\), in the chosen trivialization. The map
\((a,\eta)\mapsto a-\eta(V)\) gives a retraction onto the first summand.
The other summand of the cokernel is \(\Omega^1_{\C/S}\), identified with
\((u,v)\omega_{\C/S}\) at the node. In fact the two coordinate differentials
map to the signed opposite partials times an adjunction generator, and the
only relation is the conormal relation, since the partials are a regular
sequence. Taking double duals gives (5). On overlaps the difference between
two retractions is contraction with their difference vector field, up to sign.
This description will compute the class on each line.

On \(L_i\), sequence (5) is an extension of
\(\omega_{L_i}(D_i)=\OO_{L_i}(d-3)\) by \(\OO_{L_i}\).
For each fixed \(i\) its class ranges over the entire space
\[
                   H^1(L_i,T_{L_i}(-D_i))
\]
as the \(M_j\) vary. Here is a local verification.

\lead{Node velocities.}
Set \(M_i=0\). Away from \(D_i\) the direction \(G_0\) vanishes on \(L_i\),
so we may use the zero vector field for the retraction there. Near
\(L_i\cap L_j\), use the local lift given by
\[
          V(u)=0,\qquad V(v)=(m_j+v b)/(1-vh_v/h).
\]
Its restriction to \(u=0,\ \tau=0\) has value \(m_j(p)\partial_v\)
at the node \(p\). The differences with the zero lift on the punctured
line, paired with \(\omega_{L_i}(D_i)\), give exactly the boundary class
of these tangent vectors, up to an overall sign, for
\[
 0\longrightarrow T_{L_i}(-D_i)\longrightarrow T_{L_i}
       \longrightarrow T_{L_i}|_{D_i}\longrightarrow0 .
\]
Indeed a local differential with a simple pole pairs with the lift by
ordinary contraction off the node. Changing the lift without changing
its value adds a section of \(T_{L_i}(-D_i)\) there.
The values of \(M_j\) for \(j\ne i\) can be prescribed independently,
and \(H^1(L_i,T_{L_i})=0\). This proves surjectivity.

\lead{Balanced restrictions.}
Put \(a=\lfloor(d-3)/2\rfloor\), \(b'=d-3-a\). A general extension
on \(L_i\simeq\PP^1\) has middle bundle \(\OO(a)\oplus\OO(b')\).
Such an extension is obtained by a pair of sections of those degrees
with no common zero. The balanced condition is open, for example by
vanishing of \(H^0(\E|_{L_i}(-b'-1))\) and the splitting theorem on
\(\PP^1\). The extension classes depend algebraically on the \(M_j\)
by the local construction. Each good condition is nonempty open on the
same irreducible parameter space, so one choice works for all lines.

\lead{Passage to a smooth fibre.}

Take the corresponding bundle on the total space using \(\E\).
On every line the least degree of a summand is \(3a-s_3=d-2\) for
the symmetric cube and \(ma-s_m=d-2\) for the Frobenius pullback.
Consequently sections there interpolate arbitrary values
at its \(d-1\) nodes, and \(H^1\) vanishes. The normalization sequence
on the union of the lines gives \(H^1=0\) because the map of sections
to differences at the nodes is onto. It also gives global generation.
At a node prescribe matching values on both branches. At a smooth point
choose a section on its line first, then match its node values on the
other lines and set the remaining node values to zero.

By semicontinuity, cohomology and base change, and properness applied to
the failure locus of evaluation, both properties persist on the smooth
generic fibre. Applying the same openness argument to smooth pairs proves
the geometric lemma. Absolute Frobenius pullback commutes with restriction
here by functoriality. \end{proof}

\section{Explicit bounds for point heights}
\lead{First jets.}
Any nonempty open condition over \(\F\) on pairs of degree-\(d\) forms holds
for \((F,F_t)\) over \(K\) with probability \(1-o(1)\). Indeed take a
monic prime \(\pi\) of degree \(\lfloor n/2\rfloor\), with root \(\alpha\).
For each coefficient \(c\), the pair \((c(\alpha),c'(\alpha))\) is
uniform in the square of the residue field. The map has kernel
\((\pi^2)\) on \(A\) by separability and is onto by dimension.
Different coefficients give independent pairs. The probability of missing
a fixed nonempty principal open therefore tends to zero by the polynomial
zero bound. A nonzero specialization of its defining polynomial implies
nonvanishing over \(K\). In particular the geometric lemma applies to
\((F,F_t)\), even though differentiation restricts the possible pairs over \(K\).

\subsection{A common evaluation argument}
Suppose \(s>0\) and either \((\Sym^3 E)(-s)\) or \(E_m(-s)\)
is generated by global sections. We take \(G=F_t\).
\lead{The derivative functional.}
A point \(P\in C(K)\) of height \(h\) gives a morphism
\(P:\PP^1\to\PP^2\) with \(P^*\OO(1)=\OO(h)\).
On the generic fibre, differentiating the affine coordinate ratios gives
a functional \(E|_P\to K\) sending \(1\) to \(1\). It kills the conormal relation by the chain rule.

Taking the symmetric cube or the \(m\)-th powers of the entries
induces a nonzero functional on the corresponding untwisted bundle.
Suppose a basis of sections of the twisted bundle has local polynomial
representatives in the Euler coordinates described below, of coefficient
degree at most \(DB\). Some basis section evaluates nontrivially in
\(P^*\OO(-s)\).

At each place choose a coordinate \(X_i\) nonvanishing on the specialized
point. In this chart put \(v_j=\partial_t((X_j/X_i)(P))\). The functional
on the Euler coordinates is given by \((1,v_1,v_2,v_3)\), with \(v_i=0\).
Indeed dehomogenizing the plane differentials gives precisely these values,
and \(F_t(P)+\sum_j F_{X_j}(P)v_j=0\) in the normalized coordinates.
For the symmetric cube we use products of three entries and for the
Frobenius pullback we use their \(m\)-th powers. These are regular at the
given place, including at infinity since \(\partial_t=-t^{-2}\partial_{1/t}\).
Thus the evaluated section has no finite poles and pole order at most
\(DB\) at infinity. Since \(P^*\OO(-s)=\OO_{\PP^1}(-sh)\), we obtain
\[
                         sh\le DB. \tag{6}
\]
Only ambient chart representatives are needed at bad fibres.

\subsection{The symmetric cube}
We now prove Proposition~\ref{height}. Set \(s=s_3\), positive for \(d\ge9\).
By Lemma~\ref{geom} and the first-jet argument we may assume global
generation and vanishing of first cohomology.
On \(\PP^2\) put \(V=\OO\oplus\Omega^1\), \(W=\OO\oplus\OO(-1)^3\),
\(V_i=\Sym^i V\), \(W_i=\Sym^i W\). The Euler sequence gives
\(0\to V\to W\to\OO\to0\). The quotient \(W_i/V_i\) has a filtration
with pieces \(V_j\), \(0\le j<i\), by the number of factors from the
quotient line. This can be checked in local splittings and uses no division
by factorials. These pieces embed in sums of nonpositive line bundles.
For the filtration and line bundle cohomology see also the Stacks Project,
\href{https://stacks.math.columbia.edu/tag/0FEI}{Tag 0FEI} and
\href{https://stacks.math.columbia.edu/tag/01XS}{Tag 01XS}.
Consequently \(H^0((W_i/V_i)(-r))=0\) for \(r>0\), on the plane and
on its smooth curve \(C\). In particular \(H^0(V_i(-r))=H^1(V_i(-r))=0\)
on the plane, by the cohomology of line bundles there.

\lead{The matrix.}
Let \(S=(F_t,F_X,F_Y,F_Z)\), a section of \(W(d)\) whose restriction to
\(C\) lies in \(V(d)|_C\). Multiplication by this line in the symmetric
algebra gives on \(C\)
\[
 0\longrightarrow V_2(-d-s)|_C\xrightarrow{\,S\,} V_3(-s)|_C
       \longrightarrow (\Sym^3 E)(-s)\longrightarrow0 .
\]
The section space of the last term is the kernel on the plane
\[
 H^2(V_2(-2d-s))\ \xrightarrow{\, (F,S)\,}\
 H^2(V_2(-d-s))\ \oplus\ H^2(W_3(-d-s)). \tag{7}
\]
Indeed the hypersurface sequence identifies the kernel of the first block
with \(H^1(C,V_2(-d-s)|_C)\). In the second block we may use \(W_3\)
because \(H^1(C,V_3(-s)|_C)\to H^1(C,W_3(-s)|_C)\) is injective.
The larger target lets us use the plane lift of \(S\), which need only lie in \(V(d)\) upon restriction to \(C\).

In the Grothendieck group \([V_2]=[W_2]-[W]=6[\OO(-2)]\).
The source dimension and kernel dimension are thus
\[
 M=6\binom{2d+s+1}{2},\qquad k=4d(d-3)-4sd .
\]
For the latter use Riemann--Roch, rank four, \(\deg\Sym^3 E=6d(d-3)\)
and the vanishing above. Entries of (7) have \(t\)-degree at most \(B\).
Signed minors give a kernel basis of degree at most \((M-k)B\).

\lead{Evaluation.}
For a top cocycle \(z\) of this basis solve
\(\delta b_1=Fz,\ \delta b_2=Sz,\ \delta c=Sb_1-Fb_2\) on the plane.
The last equation is in \(W_3(-s)\), whose \(H^1\) vanishes.
The lifts are linear over the constants on the finite spans needed, so
the final degree is at most \((M-k+2)B\).
On \(C\) the images of \(c\) in \((W_3/V_3)(-s)\) glue, hence vanish.
The resulting local representatives in \(V_3(-s)\) therefore give the
desired sections by the two connecting maps. Here the cocycles for \(z\)
can be chosen from a fixed basis over the constants. Taking cochain
preimages coefficient by coefficient in \(t\) introduces no denominators.
In (6) we may take \(D=M-k+2\), giving precisely \(U(d)\). This proves
Proposition~\ref{height}.\hfill\(\square\)

\subsection{Frobenius pullbacks}
Suppose \(m\) is a power of \(p\) and \(s>0\) is an integer such that
\(E_m(-s)\) for this pair is globally generated with \(H^1=0\).
Set \(\kappa=d(d-3)\). Riemann--Roch gives
\[
              k_0=h^0(E_m(-s))=(m-1)\kappa-2sd .
\]
We will bound the coefficient degrees of a basis of sections. Put
\(S_0=(F_t^m,F_X^m,F_Y^m,F_Z^m)^t\) and use the exact sequence on \(C=C_F\)
\[
 0\longrightarrow\OO_C(-md-s)\xrightarrow{S_0}
 \underbrace{\OO_C(-s)\oplus\OO_C(-m-s)^3}_{\mathcal B}
 \longrightarrow\mathcal D\longrightarrow0 .
\]
The pulled back Euler sequence gives a surjection \(\mathcal D\to\OO_C(-s)\)
with kernel \(E_m(-s)\), since \(\sum X_i^m F_{X_i}^m=(dF)^m\)
vanishes on \(C\), also if \(p\mid d\). Thus \(H^0(\mathcal D)=H^0(E_m(-s))\).

Write \(\mathcal H_j=H^2(\PP^2_K,\OO(-j))\) and \(w(j)=\binom{j-1}{2}\)
for its dimension in the degrees used below. By the hypersurface sequence
\(H^1(\OO_C(-j))\) is the kernel of \(F:\mathcal H_{j+d}\to \mathcal H_j\).
Since \(H^0(\mathcal B)=0\), the section space is exactly the kernel of
\[
 \mathcal H_{(m+1)d+s}\longrightarrow \mathcal H_{md+s}\oplus \mathcal H_{d+s}
                  \oplus \mathcal H_{d+m+s}^3,\qquad z\longmapsto(Fz,S_0z).
 \tag{8}
\]
Use the usual Laurent monomial bases. The first block has full row rank
by duality with multiplication by \(F\). Extend those rows to a row basis
with \(r=w((m+1)d+s)-w(md+s)-k_0\) other rows.
The first rows have entry degrees at most \(B\) in \(t\), the others at
most \(mB\). Fix nonsingular pivot columns in the row basis. Taking the
signed maximal minors for each additional column gives a kernel basis over
\(K\) with polynomial entries of degree at most \((w(md+s)+mr)B\).

\lead{Lifts with polynomial coefficients.}
On the standard three-chart cover of the plane take a top Laurent cocycle
\(z\) from the basis above. Solve the ambient \v Cech equations
\[
 \delta b_1=Fz,\qquad \delta b_2=S_0z,\qquad
                   \delta c=S_0 b_1-F b_2 .
\]
Here \(z\) has twist \(-(m+1)d-s\), \(b_1\) has twist \(-md-s\),
and \(b_2\) has twists \(-d-s,-d-m-s,-d-m-s,-d-m-s\).
The first two lifts exist by (8). The last exists since its right side is
closed and \(H^1(\PP^2,\OO(j))=0\) for all \(j\). The coboundary equations are constant linear systems over
\(\F\) separately for each Laurent monomial. Thus these lifts introduce
no denominators in \(t\), and the coefficients of \(c\) have degree at most
\[
              D B,\qquad D=w(md+s)+mr+m+1 . \tag{9}
\]
On \(C\), the cochain \(c\) gives local representatives of the desired
global section in \(\mathcal D\). Indeed \(\delta c=S_0 b_1\) on \(C\),
and the two connecting maps send this section to \(b_1|_C\) and then
to \(z\). Its Euler image vanishes on \(C\) since it is a global section of \(\OO_C(-s)\).

Substituting into (6), for \(s=s_m>0\) we obtain with probability
tending to one
\[
 h(P)\le U_m(d)B,\qquad U_m(d)=4md+\frac{s_m-3}{2}
    +\frac{m(m+3)d^2/2+3m(m-2)d+m+2}{s_m}.
 \tag{10}
\]

\section{A sieve for binary restrictions}
We turn to Proposition~\ref{count}. By \S 2 only \(2dn<h\le cB\)
remains. Fix the coordinate chart as there. We impose further conditions
on \(f=f_0\), all holding with probability tending to one.
\lead{Differentiating a root.}
The irreducible \(g(T)=f(T,1)\) can be assumed separable. For any root
\(\alpha\), with the derivation \(\partial_t\) extended to \(K(\alpha)\),
we may also assume
\[
                       \alpha'\notin K+K\alpha . \tag{11}
\]
In fact \(g,g_T,Tg_T,g_t\) are generically linearly independent over \(K\).
For nonemptiness of this first-jet condition take
\(g=T^d+T+1\), \(g_t=T^2\), valid in every characteristic
in our range. Apply the first-jet argument of \S 4. Independence implies
\(g_T\ne0\) and implies (11) by differentiating \(g(\alpha)=0\) and using
irreducibility.

\lead{Bad primes.}
We use the idea of separating \(p\)-th powers from derivatives as in
Poonen's squarefree sieve \cite[\S 7]{Poonen}. In characteristic two the
binary discriminant is a square. To avoid a squarefreeness hypothesis we
count singularities of the family directly.
Here a bad prime \(\pi\) means one where the binary form vanishes identically
on reduction or there is a residue-field point in either chart with
\[
                     f=f_Y=f_t=0 \pmod{\pi},
\]
where \(Y\) now denotes the affine variable of the chart.

\lead{Small and medium primes.}
Put \(n=B+1\) and \(j=\deg\pi\). When \(2j\le n\), the two forms
\(f\bmod\pi,\ f_t\bmod\pi\) are independent uniform by the first-jet
argument. At each residue point the three conditions are independent,
giving probability \(O_d(q^{-2j})\) for badness after summing over points
and including identically zero reduction. Summing over primes with \(j>M\)
costs \(O_d(q^{-M})\).

\lead{Large primes.}
In each chart, expose all coefficients except the terms with exponents
divisible by \(p\) in the constant coefficient in \(Y\). Thus
\(f=f_*+b(t)^p\) where \(b\) is uniform of coefficient length
\(\lceil n/p\rceil\) and the derivatives are fixed. With probability
\(1-o(1)\), \(\Res_Y(f_Y,f_t)\) is nonzero of \(t\)-degree \(O_d(B)\).
Indeed coprimality with the generic degrees is a nonempty first-jet condition.
One may take a first form with derivative of maximal possible degree, then a
degree-\(d\) second form avoiding its roots.

With probability \(1-o(1)\) no prime of degree \(>n/2\) kills \(f_Y\)
identically. Two independent coefficients with positive \(Y\)-indices
prime to \(p\) would both have to vanish there. Condition on the first
being nonzero as a polynomial and consider its \(O(1)\) possible large
prime factors. The second vanishes at any one with probability at most
\(q^{-n/2}\). This also handles identically zero reduction of \(f\).

Only \(O_d(1)\) large primes divide the resultant. At each, there are at
most \(d-1\) possible affine roots of \(f_Y\), and \(f=0\) at any one
requires a specified value of \(b\) modulo the prime. This has probability
at most \(q^{-\min(j,\lceil n/p\rceil)}\). Apply the argument in both charts.

\lead{Consequences.}
At a good prime there are at most \(d\) projective roots modulo any
prime power. A multiple residue root cannot lift modulo \(\pi^2\), since
differentiating a lifted equation would force \(f_t=0\bmod\pi\).
Simple roots lift uniquely. At bad primes the sum of
\(v_\pi(\operatorname{disc} f)\deg\pi\) is bounded in probability, by the
sieve above and tightness of the valuations at each fixed prime. Here
the discriminant is a nonzero polynomial even in characteristic two.

More explicitly, for \(\Delta=\operatorname{disc} f\), at any fixed prime
the probability of \(v_\pi(\Delta)\ge r\) tends, as \(B\) grows, to the
Haar measure of that condition on the local coefficient ring. This
measure tends to zero as \(r\) grows since the zero locus of a nonzero
polynomial has measure zero. First discard the event of a bad prime above
a large fixed degree, then use this observation at the remaining finite set.
Thus outside a set of probability \(o(1)\) we can require
\(\sum_{\pi\ {\rm bad}}v_\pi(\Delta)\deg\pi\le\sqrt B\).

\lead{Counting projective roots.}
For a projective root modulo \(\pi^b\), move its lift to \((1:0)\)
by a local invertible change. In these coordinates the discriminant belongs
to the ideal generated by the constant term of \(f(1,T)\) and the square
of its linear term. Indeed on setting the constant term to zero the
discriminant is the discriminant of the remaining factor times the square
of its value at zero.

Put \(j=v_\pi(\Delta)\). If \(b>j\), the derivative valuation is at most
\(\lfloor j/2\rfloor\). Hensel's lemma gives a true local root agreeing
modulo \(\pi^{b-\lfloor j/2\rfloor}\), hence at most
\(d|\pi|^{\lfloor j/2\rfloor}\) choices in all, where \(|\pi|=q^{\deg\pi}\).

If \(b\le j\), use the trivial bound \(2|\pi|^b\) for \(j\ge2\), and
at most \(d\) choices for \(b=j=1\), when the whole form cannot vanish
modulo \(\pi\). Thus, uniformly for \(\deg x=O_d(B)\), the preceding bounds give
\[
                \#\{R\in\PP^1(A/(x)): f(R)=0\}\le q^{o(B)}. \tag{12}
\]
Here and below, any nonzero polynomial of degree \(O_d(B)\) has
\(q^{o(B)}\) monic divisors. The primes of bounded degree give polynomial
growth in \(B\) and primes of degree \(>M\) give a factor \(2^{O_d(B)/M}\).
The same proof bounds any fixed constant raised to the number of distinct
prime factors by \(q^{o(B)}\).

\section{Counting lifts modulo a square}
\lead{Fix \(f_1\) as well as \(f\).}
Given \(x,R\), lift \(R\) to a primitive column and complete it to an
\(A\)-basis \((R,T)\) of \(A^2\). For instance fix a nonzero lift of the
second coordinate, then avoid its prime factors away from \(x\) when lifting
the first. Write \(Q=\lambda R+x\mu T\), where \(\lambda\) is a unit
modulo \(x\). Put \(b_0=f(R)/x\) and \(\gamma=\dd f_R(T)\).
Expansion modulo \(x^2\) gives
\[
 f(Q)+x f_1(Q)\equiv x\lambda^{d-1}
             \bigl(\lambda b_0+\mu\gamma+f_1(R)\bigr)\pmod{x^2}.
\]
Cancelling the unit leaves one affine congruence. In particular all such
solutions lie in a translate of the polynomial lattice
\[
 \Lambda=\{\lambda R+x\mu T:\ \lambda b_0+\mu\gamma\equiv0\bmod x\}.
\]
The lattice has index \(q^{2h-\delta}\), where
\(\delta=\deg\gcd(x,b_0,\gamma)\). The first restriction costs \(h\)
dimensions and the second costs \(h-\delta\).

If \(\pi\mid\gcd(x,b_0,\gamma)\), then \(\pi^2\mid f(R)\) at a multiple
residue root. Hence \(\pi\) is bad. The square of the gcd divides
\(\Delta\) by the discriminant identity of \S 5, so \(\delta=o(B)\).
Every \(W\in\Lambda\), even with nonunit \(\lambda\), satisfies
\(x^2\mid f(W)\) by the same expansion.

\lead{Shortest vector.}
Take \(W=(u,v)^t\ne0\) in \(\Lambda\) of minimum maximum degree \(a\).
Then \(a\le h\) by dimension. The space of lattice vectors of degree
at most \(h\) parallel to \(W\) has dimension \(h-a+1\), since \(W\)
generates the intersection with its \(K\)-line over the PID \(A\).
Taking the determinant with \(W\) maps the quotient injectively to
polynomials of degree at most \(h+a\) divisible by the lattice determinant.
The lattice determinant has degree \(2h-\delta\) by Smith normal form. Thus
any translate has at most
\[
            q^{h-a+1+\max(0,a-h+\delta+1)}\le q^{h-a+o(B)} \tag{13}
\]
vectors of degree at most \(h\). We have allowed nonunit scalars only
for this upper bound.

\lead{A uniform estimate.}
There are \(q^{h+o(B)}\) pairs \((x,R)\) at most. Alternatively,
enumerate the \(q^{2a+O(1)}\) choices for \(W\). For each, \(x\) divides
the nonzero polynomial \(f(W)\) of degree \(O_d(B)\), so the divisor
bound and (12) give only \(q^{o(B)}\) pairs. Combining with (13) gives
an exponent bounded by \(h-a+\min(h,2a)+o(B)\le3h/2+o(B)\).
This already suffices for the characteristic-independent threshold.

\lead{Differentiating a short vector.}
Set \(\rho=2-1/p\). For \(a\ge h/\rho\) use the crude pair bound above.
Suppose \(a<h/\rho\).
In this second case \(v\ne0\). Indeed, \(x\mid uR_2-vR_1\), while
\(\gcd(x,R_2)\mid f(1,0)\) by unimodularity. Since \(f(1,0)\ne0\)
has degree at most \(B\), setting \(v=0\) would force \(a\ge h-B\),
impossible since \(a<2h/3\) and \(h>2dn\).

Fix \(v\) and just those terms \(u_0\) of \(u\) whose exponents are not
divisible by \(p\). Thus \(u'=u_0'\). Form
\[
    P(t,Y)=f(Y,v(t)),\qquad
    \mathcal R=\Res_Y(P,\ P_t+u_0'P_Y).
\]
The polynomial \(\mathcal R\) is nonzero. In fact \(P\) is irreducible
over \(K\), with root \(v\alpha\). If the two polynomials shared a root,
differentiating \(P(t,v\alpha)=0\) and using separability would give
\((v\alpha)'=u_0'\), contrary to (11).
Since \(x^2\mid P(t,u)\), \(x\) divides both \(P(t,u)\) and its derivative,
and hence \(x\mid\mathcal R\). This holds for repeated factors of \(x\).

There are \(q^{\rho a+O(1)}\) choices at most for \(v,u_0\).
For each, \(\deg\mathcal R=O_d(B)\) since \(a\le h=O_d(B)\), so the divisor bound and (12)
give at most \(q^{o(B)}\) pairs \((x,R)\). We need only count the pairs,
since (13) already bounds all the lifts for a pair. The resulting exponent
over both ranges is bounded by
\[
 h-a+\min(h,\rho a)+o(B)\le \frac{3p-2}{2p-1}h+o(B).
\]
\lead{Completion of the count.}
Summing over \(a\) costs \(q^{o(B)}\). Conditional on \(f,f_1\), the
remaining blocks have total rank \(d(d-1)n/2\) in the successive tests
of \S 2, since \(h>2dn\). Thus the expected number of points at height
\(h\) in this chart is bounded by
\[
                q^{\,\frac{3p-2}{2p-1}h-d(d-1)n/2+o(B)} . \tag{14}
\]
The estimate is uniform in \(f_1\) and typical \(f\). Summing as in \S 2
proves Proposition~\ref{count}. \hfill\(\square\)

\section{Comparison of the bounds}
\begin{proof}[Proof of Theorem~\ref{thm}]
For \(d=107\), \(U(d)=188788/51<11342/3=d(d-1)/3\).
For \(d\ge108\) the inequalities \((d-8)/2\le s\le d/2\) imply
\[
 \frac{U(d)}d\le17.5+\frac3d+\frac{16d+36+4/d}{d-8}
 <35.2<\frac{d-1}3 .
\]
Thus the uniform estimate in \S 6 suffices. For the smaller degrees use
the refined estimate (14) and, for \(p=2,3\), the height bound (10).
The table gives the minimum gap between the exclusion cutoff and the
upper bound over the remaining finite ranges. We use the largest prime
in each row since \(L_p(d)\) decreases with \(p\).

\begin{center}
\begin{tabular}{@{}ccccc@{}}
\toprule
\(p\)&Degrees&Upper bound&Minimum gap&Attained at \(d\)\\
\midrule
2&85--106&\(U_4\)&\(725/162\)&85\\
3&91--106&\(U_3\)&\(692/21\)&92\\
5, 7&103--106&\(U\)&\(5437/456\)&104\\
11--61&105--106&\(U\)&\(1039/1267\)&106\\
\bottomrule
\end{tabular}
\end{center}
These entries follow by substitution with \(a=\lfloor(d-3)/2\rfloor\)
and \(s_m=ma-d+2\). In each case choose a fixed \(c\) strictly between
the upper bound and \(L_p(d)\). Outside the union of two events of
probability \(o(1)\), the curve is smooth, every rational point would
have height at most \(cB\), and there is no such point.
\end{proof}

\section{Maximal Kodaira--Spencer rank}
Favale and Pirola \cite{FP} proved that every smooth complex plane curve
admits a plane deformation of maximal variation. Here we give a
characteristic-independent argument for a general pair.
Kim's Theorem 2 \cite{Kim} gives \(h_{\omega}(P)\le(2+\varepsilon)d(P)
+C(X,\varepsilon)\) under maximal Kodaira--Spencer rank. For a rational
section over \(\PP^1\), \(d(P)=-2\). As the equation varies, the dependence
of the additive constant on the surface is decisive. The method of \S 4 controls
the plane height directly. The proof above does not require maximal rank.

\begin{prop}
For \(d\ge4\) the connecting map
\(H^0(C,\omega_C)\to H^1(C,\OO_C)\) for the extension \(E(F,G)\)
is an isomorphism on a nonempty open set of smooth pairs. In particular
this holds for \((F,F_t)\) with probability tending to one.
\end{prop}
\begin{proof}
Use the family of \S 3,
but now take direction \(G=\tau J\) with \(J\) a degree-\(d\) form. The
same double dual construction gives (5), because \(G\) lies in the
relative Jacobian ideal at every node. The connecting map of (5) on
global sections specializes to that of its central fibre. Indeed the
dimensions of \(H^0(\omega)\) and \(H^1(\OO)\) are the arithmetic genus
on both fibres, by duality and connectedness, so base change applies.

On the central fibre, sections of \(\omega\) correspond to residues on
the oriented edges of the complete graph on the lines. They have zero
signed sum at every vertex, since the two residues at a node are opposite
and each line is rational. Conversely such residues give unique differentials
on the lines by partial fractions. Also \(H^1(\OO)\) is the space of
edge values modulo differences of vertex constants, by normalization.

The boundary map sends the residue at each node \(p\) to that residue
times a nonzero scalar times \(J(p)\) in the edge quotient. To check
this, use the local equation \(uv+\tau h\) of \S 3 and write the divided
direction as \(\tau j\). On the central fibre away from the nodes use the
zero lift. Near the node take
\[
            V(u)=\frac{-u j}{h-u h_u},\qquad V(v)=0.
\]
Then \(\dd F_\tau(V)=G\) in the local trivialization since \(\tau=-uv/h\).
On the branch \(v=0\) contraction against a differential with leading term
\(r\,du/u\) extends regularly with value \(-r j(p)/h(p)\). On the
other branch it is zero. The jump at the node gives the claimed edge value
up to the orientation convention.

Fix a spanning tree. Prescribe \(J(p)=0\) on its edges and nonzero values
elsewhere. This interpolation is possible, since the product of all lines
except the two through a chosen node, times a suitable quadratic, isolates
that node. Residues on the complementary edges give coordinates on the
cycle space, by solving successively along the tree. Cochains supported
on the complementary edges map isomorphically to the edge quotient.
The connecting map is therefore invertible in every characteristic
under consideration.

It follows by specialization and openness that the smooth general pair
has maximal rank. By \S 4 the same is true for \((F,F_t)\) with probability
\(1-o(1)\).
\end{proof}

\section{The remaining interval for septics}
We specialize to characteristic three.
In degree seven the geometric lemma applies with \(s=1\).
The bound in (10) with \(m=3\) becomes \(h\le592B\). The improved counting argument
also gives an exclusion through \((15-\varepsilon)B\), as follows.
Use a typical \(f\) as in \S 5. The independence witness there still works.
The small-height argument of \S 2 suffices through \(7n/3\),
where the exponent \(3h-8n\) is still at most \(-n\) for \(h\ge n\).

For \(7n/3<h\le12n\), put \(z=h/n\). For each height there are at most
\(q^{2h+o(B)}\) candidate triples after fixing \(f\), by (12) and the
\(q^{h+2}\) bound for lifting a projective root to \(Q\)
of degree at most \(h\). Indeed there is one unit scalar modulo \(x\) and
two free top coefficients. We claim
\[
 \frac{w_j}{n}\ \ge\ \min\left(z,\,1+j\min\{1,\max(0,(z-j)/7)\}\right)
                   \qquad(0\le j\le6).
\]
By (2), evaluation is injective through coefficient length
\(\ell=\max(0,\min(n,\lceil(h-jB)/7\rceil))\), giving \((j+1)\ell\)
dimensions there. Increasing the length by one increases the dimension by
at least one until the image is all of \(A/(x)\). Otherwise the image
is stable under multiplication by \(t\) and contains the evaluated
monomials, which generate the unit ideal. At length zero the first step
also increases rank. This proves the claim.

For \(7/3\le z\le10\) use \(w_0=n\), the displayed bounds for \(w_1,w_2\)
and four copies of the bound for \(w_3\), by monotonicity. This gives
\[
 \frac{\sum_{j=0}^6 w_j}{n}-2z
 \ \ge\ \frac{8+z-(z-8)_+-2(z-9)_+}{7}>1,\qquad
             x_+=\max(x,0).
\]
For \(10\le z\le12\) the first four ranks sum to \(10n\). The next
three are each at least \(n(1+4\min(1,(z-4)/7))\), leaving a margin
of at least \(n\) over \(2h\). Apply (3).
For \(h>12n\), (2) precludes all relations for \(j\le5\) with coefficient
degree at most \(B\). These are exactly the remaining ranks in (14).
The argument of \S 6 applies since \(3h/5<h-B\), and (14) becomes
\(q^{7h/5-21n+o(B)}\), as required.

Thus for every fixed \(\varepsilon>0\), with probability tending to one,
any point on a septic would have \((15-\varepsilon)B<h\le592B\).
The calculation in \S 8 establishes maximal rank in this family as well.

\appendix
\section{An alternative geometric argument in characteristic three}
In degree \(500\) we can avoid both the degeneration and the refined count.
We use \S 2 and the polynomial representatives of \S 4 with \(m=9\),
giving a separate proof of the required global generation.

Fix a smooth plane curve of degree \(d=500\) over an algebraically closed
field of characteristic three. As \(G\) varies, the classes of \(E(F,G)\)
span an image of dimension \(R=N-9\) in \(H^1(T_C)\). Indeed the normal
sequence gives the image of \(H^0(\OO_C(d))\), of dimension \(N-1\),
with kernel of dimension \(8\). To see the latter, \(H^0(T_C)=0\) and
the restricted Euler sequence gives \(h^0(T_{\PP^2}|_C)=8\). The
map \(H^1(\OO_C)\to H^1(\OO_C(1))^3\) is injective by duality with
multiplication of forms of degree \(d-4\) by the three coordinates.

\lead{Line quotients.}
For a general class in this image, every line quotient of \(E\) has
degree at least \(L=\lceil R/2\rceil\). A quotient of degree \(l<L\)
must receive a nonzero map from \(\OO_C\) since \(l<\kappa\).
Thus it is \(\OO_C(D)\) for an effective divisor of degree \(l\), and
the kernel maps into \(\omega_C\) as \(\omega_C(-D)\). The extension
splits on pullback to this subline. For a fixed \(D\), the kernel of
\(H^1(T_C)\to H^1(T_C(D))\) has dimension at most \(l\) by the divisor
sequence. Varying \(D\) adds at most \(l\) dimensions, and \(2l<R\).

For a rank-two bundle \(V\), a line quotient of \(\Fr^*V\) of degree \(b\)
either descends from a quotient of degree \(b/3\) or satisfies
\(3\deg V-b\le b+\kappa\). Indeed, the second fundamental form of its
kernel for the canonical connection maps it into the quotient tensored
with \(\omega_C\) \cite[\S 2.6]{JRXY}. If zero, the kernel has coordinate
ratio a cube at the generic point and descends by saturation.
Applying the inequality twice gives a lower bound
\(\min(9L,3\kappa,4\kappa)=9L\) for quotients of \(E_9\).

\lead{Numerical check.}
Here \(R=125742\), \(L=62871\), \(\kappa=248500\). Choose \(s=625\).
Then \(9L>\kappa+sd+1\). By Serre duality
\(H^1(E_9(-s)(-P))=0\) at every geometric point, since a nonzero dual map
would yield a quotient of degree at most \(\kappa+sd+1\).
Thus \(E_9(-s)\) is globally generated with vanishing \(H^1\), a nonempty
open condition on pairs. The first-jet argument applies. By (9),
\[
 \frac{D}{s}=\frac{54d^2+189d+11}{s}+36d+\frac{s-3}{2}
          <40063<41750=\frac{d(d+1)}6 .
\]
The elementary cutoff (1) now gives density one in degree \(500\).
\hfill\(\square\)

\end{document}